\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.12in,textheight=9.05in,centering,headheight=14pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{21,66,107}
\usepackage[unicode,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdfauthor={Mingchang Liu},pdftitle={Landau levels and the scalar index of harmonic two-spheres}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\begin{document}
\title[Landau levels and harmonic two-spheres]{Landau levels and the scalar index of harmonic two-spheres}
\author{Mingchang Liu}
\date{}
\subjclass[2020]{Primary 35P15, 58E20. Secondary 35J10, 58J50.}
\keywords{Magnetic Dirichlet Laplacian, Landau levels, harmonic maps, spectral index, nullity}
\begin{abstract}
For a constant magnetic field \(B>0\) on a bounded simply connected
planar domain \(U\), the inclusive Dirichlet count satisfies
\(N_{B,U}((2m+1)B)\le mB|U|/(2\pi)\) for integers \(m\ge1\).
An annulus violates the proposed Frank--Loss--Weidl extension
to general domains for strict counts and small positive Riesz orders.
Perforated disks give positive relative excess for each fixed \(m\).
The same first-order identity gives \(2i+\ell=4d+1\) for the scalar
index and nullity of a harmonic two-sphere of energy \(4\pi d\),
answering a question of Ejiri.
\end{abstract}
\maketitle
\section{Introduction}

At an eigenvalue, a count may include the whole eigenspace, exclude it,
or assign it half its dimension. Two problems in spectral geometry lead
to different choices. On a simply connected domain the Dirichlet count at a Landau level
admits an upper bound even when the entire eigenspace is included.
For the scalar operator of a harmonic sphere it is the count with half
the nullity that has an exact formula.

\subsection{The magnetic counting function}
Let \(U\subset\mathbb R^2\) be a bounded open set and \(B>0\).
Write \(H_{B,U}\) for the Dirichlet realization of
\((-\mathrm{i}\nabla-a)^2\) with \(a(x,y)=B(-y,x)/2\).
Its form domain is \(H^1_0(U;\mathbb C)\). We put
\[
 N_{B,U}(E)=\#\{j:\lambda_j(H_{B,U})\le E\},\quad
 E_m=(2m+1)B,\quad \Phi(U)=\frac{B|U|}{2\pi}.
\]
Eigenvalues are repeated according to multiplicity. The levels of the
whole-plane operator are \(E_0,E_1,\ldots\), each with density \(B/(2\pi)\).

Frank, Loss and Weidl \cite[Theorem~2.2]{FLW} bounded the strict
count on tiling domains by the whole-plane density of states times
the area. They asked after their equation (2.9) whether that bound and its Riesz
mean versions for \(0<\gamma<1\) extend to arbitrary domains.
Baur \cite[Theorem~1.3 and Corollary~1.4]{BaurDisk} proved the counting
bound on a disk by an exact formula at the Landau levels.

\begin{theorem}\label{thm:landau}
For every bounded simply connected planar domain \(U\), every \(B>0\)
and every integer \(m\ge1\),
\begin{equation}\label{eq:step}
  N_{B,U}(E_m)\le \lfloor m\Phi(U)\rfloor .
\end{equation}
No regularity of the boundary is required.
\end{theorem}

Thus for \(E_{m-1}<E\le E_m\) the count is at most \(m\Phi(U)\).
The lowest eigenvalue is strictly above \(B\). Integration gives the
corresponding Riesz mean bounds. Replacing the magnetic density of states
by the free Weyl term can give a false assertion even on tiling domains
\cite{FLW}.

A single hole changes the answer. For a suitable annulus with
\(\Phi(U)<n\), at least \(n\) eigenvalues lie \emph{strictly} below \(3B\).
Consequently the counting inequality fails in general, as does the
moment inequality for all sufficiently small positive exponents.
For every fixed \(m\ge1\) there are connected smooth domains of arbitrarily
large area with a relative excess bounded away from zero
(Propositions~\ref{mag:annulus} and~\ref{mag:perforated}). All these
examples use the same smooth vector potential \(a\) as in the theorem.
On a smooth domain with \(h\) holes the excess is at most \(mh\)
by Proposition~\ref{mag:holes}. If one allows arbitrary topology,
the optimal ratio of count to bound tends, as \(m\to\infty\), to
the optimal constant in the ordinary Dirichlet P\'olya inequality
(Proposition~\ref{mag:limit}).

\subsection{The scalar index}
Let \(F:S^2\to S^q\) be a smooth harmonic map between unit round spheres. Set
\[
  d=\frac1{8\pi}\int_{S^2}|\nabla F|^2\,dA,\qquad
  L_F=-\Delta_{S^2}-|\nabla F|^2 .
\]
We take \(\Delta=\operatorname{div}\nabla\) and call \(d\) the harmonic degree.
Thus the energy \(\tfrac12\int_{S^2}|\nabla F|^2\,dA\) is \(4\pi d\).
Let \(i\) be the number of negative eigenvalues of \(L_F\) and
\(\ell=\dim\ker L_F\). These are scalar invariants. The second variation
of the map energy acts on vector fields along \(F\). For the energy
and area indices of linearly full harmonic two-spheres, see
Maeda \cite[Theorem~C]{Maeda}.

\begin{theorem}\label{thm:harmonic}
For every smooth harmonic map \(F:S^2\to S^q\), the scalar index \(i\)
and nullity \(\ell\) of \(L_F\) satisfy
\[
                  2i+\ell=4d+1 .
\]
\end{theorem}

For a nonconstant rational map of degree \(d\), the generic nullity is three
and the generic index is \(2d-1\) \cite[Theorem~23]{MR}.
See also Ejiri and Kotani \cite{EK}. Montiel and Ros
\cite[Theorem~25]{MR} obtained \(i=4\) for the exceptional
degree-three maps with \(\ell=5\).
Ejiri \cite[p.~207, Problem~(4.1)]{Ejiri}
asked whether the index equals \(2d-1-\nu\) whenever \(\ell=3+2\nu\).
Theorem~\ref{thm:harmonic} gives this value, including at maps with extra
eigenfunctions. For the general prediction see Karpukhin
\cite[Remark~3.16]{Karpukhin}, who attributes it to
Ejiri \cite[p.~116]{Ejiri98}. The deformation in
\cite[Theorem~3.8 and proof of Proposition~3.14]{Karpukhin}
reduces the spectral index and nullity to those of a map into
\(S^2\). We give a direct proof for all target dimensions.
Karpukhin's lower bound \(i+\ell\ge 2d+2\)
\cite[Proposition~3.14]{Karpukhin}, used for instance in
\cite[(6.4)]{GZ}, gives only \(i\ge 2d-1-2\nu\) in this case.

Let \(f:X\to S^2\) be a meromorphic map of degree \(d>0\) on a
connected closed Riemann surface of genus \(g\). For the pullback
of the round metric let \(i\) now count eigenvalues strictly below
\(m(m+1)\), including zero, and let \(\ell\) be the multiplicity at that level.
We use the Friedrichs extension at the branch points.

\begin{theorem}\label{thm:pullback}
For the pullback metric of any such \(f:X\to S^2\) and every integer \(m\ge1\),
\[
 \left|i+\frac{\ell}{2}-m(m+1)d-\frac12+\frac g2\right|
      \le\left(m+\frac12\right)g.
\]
In particular \(2i+\ell=2m(m+1)d+1\) when \(X=S^2\).
\end{theorem}

At \(m=1\) the three coordinate functions of \(f\) give
\(\ell\ge3\), hence \(i\le2d+g-1\).
Montiel and Ros \cite[Some problems]{MR} asked whether the genus-zero
bound \(i\le2d-1\) holds in every genus. Nayatani's degree-three
torus example \cite[Theorem~5]{Nayatani} has \(i=6\) for a range of
parameters, attaining \(2d+g-1\) in genus one.

In genus zero the formula at every level can also be read off from
Theorem~\ref{thm:harmonic}. Compose \(f\) with the Veronese map
\(V_m:S^2\to S^{2m}\) given by a normalized basis of spherical harmonics
of order \(m\) \cite[Example~2.4]{Karpukhin}. The eigenvalue equation
and \(|V_m|=1\) give \(|\nabla V_m|^2=m(m+1)\). The composite is harmonic
by conformality of \(f\), with harmonic degree \(m(m+1)d/2\).
Section~\ref{cl:applications} identifies the scalar counts with the
pullback counts even at branch points and gives a direct proof
in every genus.
On a torus the formula becomes exact again after a nontrivial unitary twist
(Theorem~\ref{thm:torus}).

\subsection{The common calculation}
We use Hermitian inner products linear in the first entry.
In both proofs a scalar first-order operator \(A\)
and a system \(P\) are related by a column \(M\) satisfying
\[
 P(Mu)=M(Au),\qquad [P,P^\sharp]=MM^* .
\]
Here \(\sharp\) denotes formal adjunction of local coefficients
for flat coordinate area. On a closed surface \(A=2\partial_{\bar z}\)
and \(P^\sharp\) maps sections to bundle-valued one-forms.
Expanding the squares and integrating by parts gives, up to a boundary term,
\begin{equation}\label{eq:introsquares}
 \|Au\|^2-\|Mu\|^2
  =\|Au-M^*w\|^2+\|Pw\|^2-\|P^\sharp w-Mu\|^2 .
\end{equation}
The two uses of this identity can be read separately.
On a domain we solve \(P^\sharp w=Mu\) and make the boundary term
positive on nonzero admissible traces by imposing Fourier conditions.
Adding a homogeneous solution meets these infinitely many conditions
up to a finite-dimensional obstruction. Too many eigenvalues strictly
below the level would give a lifted trial of negative form, contrary
to \eqref{eq:introsquares} with its boundary term.
To exclude equality on rough domains we shift the Fourier cutoffs
slightly. Along an exhaustion this forces a limiting trial to satisfy
\(Au=0\), which is impossible for a nonzero Dirichlet function.

Tang and Wang \cite[Secs.~2--3]{TW} use boundary transport
with a unilateral shift for the nonmagnetic problem. Here the field
determines the weights of a finite shift, and the determinant of
the boundary transport relates the Fourier cutoffs to the flux.
For related spectral boundary conditions in a scalar Pauli problem,
see Fournais et al.\ \cite[Secs.~4 and 6]{Fournais}.
On a closed surface the same equation has finitely many
obstructions. Solving instead \(Pw=0\), \(Au=M^*w\) gives the reverse
estimate. The difference between the two estimates is controlled by
the intersection of the scalar solution space for all three equations
with its complex conjugate.

\section{Counting at a Landau level}\label{sec:magnetic}

On a smooth simply connected approximating domain \(V\) we
impose a boundary condition on a system of \(m\) first-order
equations. At cutoff zero the number of compatibility conditions is at most
\(\lfloor m\Phi(V)\rfloor\). The point of using the angle of a Riemann
map on the boundary is that a small change in the Fourier cutoff then
gives an estimate independent of the perimeter. We will need this
estimate to count eigenvalues \emph{at} \(E_m\) when \(U\) has rough
boundary.

\subsection{The first-order system}

In the symmetric gauge \(a=B(-y,x)/2\), set
\[
 D=2\partial_{\bar z},\qquad A=D+Bz/2,\qquad
 A^\sharp=-2\partial_z+B\bar z/2.
\]
The symbol \(\sharp\) denotes formal adjunction. Direct expansion gives
\([A,A^\sharp]=2B\) and, for \(u\in H^1_0(U)\),
\begin{equation}\label{mag:scalar}
 \|(-\mathrm{i}\nabla-a)u\|^2=B\|u\|^2+\|Au\|^2.
\end{equation}
The last identity follows first on test functions and then by density.
In particular \(\lambda_1(H_{B,U})>B\). Indeed, if \(Au=0\), then
\(v=e^{B|z|^2/4}u\) belongs to \(H^1_0(U)\) and satisfies \(Dv=0\).
Since \(\|Dv\|=\|\nabla v\|\) on this space, \(v=0\).

Fix \(m\ge1\). On the standard basis \(e_0,\ldots,e_{m-1}\) of
\(\mathbb C^m\), define
\[
 Se_0=0,\qquad Se_j=\sqrt{2B(m-j)}\,e_{j-1}\quad(1\le j<m).
\]
Put \(P=AI-S\) and \(Mu=\sqrt{2Bm}\,u e_0\).
The weights of \(S\) cancel the scalar commutator on all but the first
coordinate. More precisely,
\begin{equation}\label{mag:comm}
 P(Mu)=M Au,\qquad
 [P,P^\sharp]=2BI+[S,S^*]=2Bm\,e_0e_0^*=MM^*.
\end{equation}
Thus the form of \(H_{B,U}-E_m\) is \(\|Au\|^2-\|Mu\|^2\).

For now let \(V=F(\mathbb D)\), where \(F\) is conformal and univalent
on a neighborhood of the closed disk. Write \(P=\nabla_x+\mathrm{i}\nabla_y\)
with \(\nabla_j=\partial_j-\mathrm{i}\mathcal A_j\), where
\[
 \mathcal A_x=a_x I+(S-S^*)/(2\mathrm{i}),\qquad
 \mathcal A_y=a_y I-(S+S^*)/2 .
\]
Parametrize the boundary counterclockwise by
\(b(\theta)=F(e^{\mathrm{i}\theta})\). For \(w\in H^1(V,\mathbb C^m)\) denote
its trace in this parameter by \(h(\theta)\). On the circle put
\[
 C(\theta)=\mathcal A(b(\theta))\cdot b'(\theta),\qquad
 T=-\mathrm{i}\,\frac{d}{d\theta}-C(\theta).
\]
The Green identity in this parameter is
\begin{equation}\label{mag:green}
 \|P^\sharp w\|^2
 =\|Pw\|^2+\|M^*w\|^2+2\langle Th,h\rangle .
\end{equation}
Here the last pairing uses \(d\theta\). To check the sign, the
difference \(|P^\sharp w|^2-|Pw|^2\) is
\(4\operatorname{Im}((\nabla_x w)^*\nabla_y w)\).
Integrating the antisymmetric part by parts gives the interior term
\(w^*2\mathrm{i}[\nabla_x,\nabla_y]w=w^*MM^*w\) and the boundary integral
\(2\int_0^{2\pi}h^*Th\,d\theta\).
The formula extends by density using the
\(H^{-1/2},H^{1/2}\) pairing.

For \(u\in H^1_0(V)\) the first identity in \eqref{mag:comm} gives
\(\langle P^\sharp w,Mu\rangle=\langle M^*w,Au\rangle\).
Completing squares in \eqref{mag:green} yields
\begin{equation}\label{mag:squares}
 \begin{split}
 \|Au\|^2-\|Mu\|^2
   &=\|Au-M^*w\|^2+\|Pw\|^2+2\langle Th,h\rangle\\
   &\hspace{1em}-\|P^\sharp w-Mu\|^2 .
 \end{split}
\end{equation}
Our task is to solve \(P^\sharp w=Mu\) while keeping only the positive
frequencies of \(T\) in the trace of \(w\). We compute the cokernel
of the map taking a homogeneous solution to its discarded modes.

\subsection{The boundary condition}

For \(\delta\ge0\), let \(\Pi_\delta\) be the spectral projection of
\(T\) onto \((-\infty,\delta]\). We use it on \(H^{1/2}\) of the
circle. The Fourier representation below shows it is bounded there.

\begin{lemma}\label{mag:lift}
Let \(V\) and \(T\) be as above. On any finite-dimensional subspace
of \(C^\infty_c(V)\), the solvability of
\[
  P^\sharp w=Mu,\qquad \Pi_\delta h=0,\qquad
  w\in H^1(V,\mathbb C^m)
\]
imposes at most \(\lfloor m\Phi(V)+m\delta\rfloor\) linear
conditions on \(u\).
\end{lemma}

\begin{proof}
Let \(Y'=\mathrm{i}CY\), \(Y(0)=I\), and choose a unitary matrix \(Q\) with
\[
 Y(2\pi)Q=Q\operatorname{diag}(e^{2\pi\mathrm{i}\alpha_j})_{0\le j<m}.
\]
The identity for the determinant of \(Y\) allows the real lifts to be
chosen with
\[
 \sum_j\alpha_j=\frac{1}{2\pi}\int_0^{2\pi}\operatorname{tr} C\,d\theta
                =m\Phi(V).
\]
The last equality follows from Stokes' theorem since the constant
matrices added to \(a_x I,a_y I\) have trace zero.
The unitary frame \(G(\theta)=Y(\theta)Q\operatorname{diag}
(e^{-\mathrm{i}\alpha_j\theta})\) is periodic, and its determinant has winding
number zero. The columns \(G e_j e^{\mathrm{i}n\theta}\) are eigenvectors of
\(T\) with eigenvalue \(n-\alpha_j\). Thus in this frame
\(\Pi_\delta\) keeps the modes \(n\le k_j=\lfloor\alpha_j+\delta\rfloor\)
in coordinate \(j\).

To find all possible traces, set
\[
 K(z)=\exp\big(B|z|^2 I/4-zS^*/2\big).
\]
Then \(P^\sharp(Kv)=-2K\partial_z v\).
A particular solution \(w_u\) is obtained by convolving the zero
extension of \(K^{-1}Mu\) with \(-1/(2\pi\bar z)\) and multiplying
the result by \(K\). It is smooth and linear in \(u\). The other
solutions are \(w_u+Kv\) with \(v\) antiholomorphic in \(H^1(V)\).
The traces of \(v\circ F\) are precisely the vector functions in
\(H^{1/2}\) supported on \(n\le0\), as follows by extending each mode
by its antiholomorphic monomial on the disk.

Write \(\mathcal H_{\mathbf k}\) for the \(H^{1/2}\) space with
coordinate cutoffs \(k_j\), and \(Q_{\mathbf k}\) for the Fourier
projection onto it. The map taking a homogeneous solution to its
projected trace in the frame \(G\) is therefore
\[
 L\colon\mathcal H_{\mathbf0}\longrightarrow\mathcal H_{\mathbf k},
 \qquad v_b\longmapsto Q_{\mathbf k}(Jv_b),\qquad
 J(\theta)=G(\theta)^*K(b(\theta)).
\]
Its Fredholm index is \(-\sum_j k_j\). Indeed, the commutator of
\(Q_{\mathbf0}\) with multiplication by a smooth matrix loop is
compact on \(H^{1/2}\), by approximation in \(C^1\) by trigonometric
polynomials, for which the commutator has finite rank. Consequently
the compression of \(J^{-1}\) inverts the compression of \(J\)
modulo compact operators. The latter compression has index zero.
The exponential \(K\) contracts to the identity by scaling its exponent,
and the unitary loop \(G\) contracts since its determinant has degree
zero and \(SU(m)\) is simply connected (trivial for \(m=1\)).
These homotopies can be taken smooth, giving norm-continuous paths
of compressions. Finally \(L\) differs by finite rank from this compression
followed by \(Q_{\mathbf k}:\mathcal H_{\mathbf0}\to\mathcal H_{\mathbf k}\).
In coordinate \(j\) the latter map misses \(k_j\) modes if \(k_j>0\)
and kills \(-k_j\) modes if \(k_j<0\). In either case the index
changes by \(-k_j\).

In fact \(L\) is injective. A homogeneous solution in its kernel has
\(\Pi_\delta h=0\). All surviving eigenvalues of \(T\) are strictly
positive. By \eqref{mag:green}, \(h=0\) and \(Pw=0\). The matrix
\[
 H(z)=\exp\big(B|z|^2 I/4-\bar z S/2\big)
 \quad\text{satisfies}\quad D(Hw)=HPw,
\]
so \(Hw\) is holomorphic with zero trace, hence vanishes. The
obstruction to cancelling the projected trace of \(w_u\) thus has
dimension at most
\(\dim\operatorname{coker}L=\sum_j k_j\le m\Phi(V)+m\delta\).
\end{proof}

For smooth simply connected \(V\), the choice \(\delta=0\) gives
\(N_{B,V}(E_m)\le\sum_j\lfloor\alpha_j\rfloor\), as proved in
Proposition~\ref{mag:holes} below with \(h=0\).
At \(m=1\) this is \(\lfloor\Phi(V)\rfloor\), attained on disks
by Baur's formula \cite[Theorem~1.3]{BaurDisk}.

\subsection{Counting the endpoint on rough domains}

\begin{proof}[Proof of Theorem~\ref{thm:landau}]
Let \(N=\lfloor m\Phi(U)\rfloor+1\). Choose \(\delta>0\) so small that
\[
                       m\Phi(U)+m\delta<N .
\]
This leaves room for the shifted projection \(\Pi_\delta\) on
every smooth subdomain of the form in Lemma~\ref{mag:lift}.

Suppose that \(\lambda_N(H_{B,U})\le E_m\). Fix a Riemann map
\(f\colon\mathbb D\to U\), put \(f_r(\zeta)=f(r\zeta)\) and
\(V_r=f_r(\mathbb D)\), and let \(r\uparrow1\).
There are \(N\)-dimensional spaces of test functions in
\(C^\infty_c(V_r)\) on which
\[
 \|Au\|^2-\|Mu\|^2\le\epsilon_r\|u\|^2,\qquad \epsilon_r\downarrow0.
\]
Indeed, approximate an orthonormal family of the first \(N\)
eigenfunctions in \(H^1_0(U)\) by compactly supported smooth
functions. Both the mass and the form matrices converge, and every
fixed compact support eventually lies in \(V_r\).

By the lemma some unit vector \(u_r\) in each space admits a lift
\(w_r\) with \(P^\sharp w_r=Mu_r\) and \(\Pi_\delta h_r=0\).
The remaining frequencies of \(T\) exceed \(\delta\), so
\eqref{mag:squares} gives
\begin{equation}\label{mag:slack}
 \|Au_r-M^*w_r\|^2+\|Pw_r\|^2
     +2\delta\int_0^{2\pi}|w_r(f_r(e^{\mathrm{i}\theta}))|^2\,d\theta
       \le\epsilon_r .
\end{equation}

To pass to the limit set \(W_r=(Hw_r)\circ f_r\), with \(H\)
as in the proof of the lemma. Both \(H\) and \(H^{-1}\) are bounded on
the fixed bounded set \(U\). By conformal change of variables,
\[
 \|D W_r\|_{L^2(\mathbb D)}
       =\|HPw_r\|_{L^2(V_r)}\longrightarrow0,\qquad
 \|W_r\|_{L^2(\partial\mathbb D)}\longrightarrow0.
\]
The Cauchy--Pompeiu formula now gives \(W_r\to0\) in \(L^2(\mathbb D)\).
Indeed, the boundary term extends the nonnegative Fourier modes
holomorphically, a bounded map from boundary to area \(L^2\) by
Parseval's identity. The area term is bounded on \(L^2\) by the
integrability of \(|z|^{-1}\) on the disk of radius two. The estimate
extends from smooth functions to \(H^1\) by density.

The inverse images under \(f_r\) of any compact subset of \(U\)
lie eventually in a fixed smaller disk on which \(f_r'\) is uniformly
bounded. Hence \(w_r\to0\) locally in \(L^2(U)\), and
\eqref{mag:slack} gives the same conclusion for \(Au_r\).
By the form bound, \eqref{mag:scalar} and boundedness of \(a\), the zero extensions
of \(u_r\) are bounded in \(H^1_0(U)\). Rellich compactness gives a
subsequence converging weakly in \(H^1\) and strongly in \(L^2\) to
a unit vector \(u\) with \(Au=0\). This contradicts the strict lower
bound at \(B\) and proves \(N_{B,U}(E_m)<N\).
\end{proof}

For \(U\) as in Theorem~\ref{thm:landau} and
\(E_{m-1}<\lambda\le E_m\) the count is at most
\(m\Phi(U)\), and it vanishes for \(\lambda\le B\). Thus
\begin{equation}\label{mag:symbol}
 N_{B,U}(\lambda)\le\Phi(U)\,\#\{j\ge0:E_j<\lambda\}.
\end{equation}
In particular the symbol on the right is left-continuous even though
the eigenvalue count includes equality. Integrating the strict count
against \(\gamma(\lambda-t)^{\gamma-1}\,dt\) on \(0<t<\lambda\) gives
\begin{equation}\label{mag:moments}
 \operatorname{Tr}(\lambda-H_{B,U})_+^\gamma
 \le \Phi(U)\sum_{j\ge0}(\lambda-E_j)_+^\gamma,\qquad \gamma>0.
\end{equation}
For the strict count and moments on tiling domains see Frank, Loss and Weidl
\cite[Theorem~2.2]{FLW}. For \(\gamma\ge1\), \eqref{mag:moments} holds on every
domain of finite area by the argument of Erd\H{o}s, Loss and Vougalter
\cite[p.~898]{ELV}. See \cite[(2.9), Theorem~4.1]{FLW} for an independent proof.

\subsection{The cost of inner boundary components}

For a smooth domain \(V\) with holes parametrize each boundary curve
by a conformal disk map onto the side containing \(V\), filling in
the other complementary components. At an inner curve the disk maps
to the exterior in the Riemann sphere, with the origin sent to infinity.
These maps are smooth up to the circle by the Kellogg--Warschawski
theorem \cite[Theorems~3.5--3.6]{Pom}. They orient each curve with \(V\)
on the left.

\begin{proposition}\label{mag:holes}
Let \(V\) be a bounded connected domain with smooth boundary consisting
of one outer curve and \(h\) inner curves. Fix \(B>0\) and an integer
\(m\ge1\). On each oriented curve \(r\), write \(C_r\) for the matrix
\(C\) of Section~\ref{sec:magnetic} in its circle parameter and solve
\(Y_r'=\mathrm{i}C_rY_r\), \(Y_r(0)=I\). Write the eigenvalues of \(Y_r(2\pi)\)
as \(e^{2\pi\mathrm{i}\alpha_{rj}}\), choosing real lifts with
\(\sum_j\alpha_{rj}=(2\pi)^{-1}\int_0^{2\pi}\operatorname{tr}C_r\,d\theta\).
Then
\[
 N_{B,V}(E_m)\le mh+\sum_{r,j}\lfloor\alpha_{rj}\rfloor
                 \le \lfloor m\Phi(V)\rfloor+mh .
\]
The sum of floors is independent of the lifts with the prescribed sums.
\end{proposition}

\begin{proof}
Take \(\delta=0\) on every curve. To correct a particular solution
use \(K\) times a sum of antiholomorphic functions, one on each
filled domain, of class \(H^1\) in its disk coordinate. Each exterior function must vanish at infinity.
In disk coordinates the trace on its own circle therefore has modes
\(n<0\), while the outer trace has modes \(n\le0\).
The trace maps to the other curves are compact into \(H^{1/2}\)
by interior derivative estimates on compact subsets of the disk.
Thus the projected trace map on this direct sum is a compact
perturbation of the diagonal maps in Lemma~\ref{mag:lift}, with
\(m\) constant modes removed from the source on each inner curve.
Its index is \(-mh-\sum_{r,j}\lfloor\alpha_{rj}\rfloor\).

This map is injective. The Green identity with all the boundary terms
first shows, as in the lemma, that the total homogeneous solution
vanishes on \(V\). Each exterior summand then extends across its
hole as minus the sum of the others. It is antiholomorphic on the
sphere and vanishes at infinity, so it is zero. The remaining outer
summand also vanishes.

On the spectral subspace through \(E_m\) the right hand side \(Mu\)
is smooth up to the boundary. For the particular solution extend
\(K^{-1}Mu\) smoothly with compact support, first on a basis.
If the dimension exceeded the cokernel dimension, some nonzero \(u\)
would admit a lift with strictly positive boundary frequencies.
By \eqref{mag:squares} \(w\) would have zero trace and \(Pw=0\) in \(V\).
As before this implies \(w=0\), hence \(Mu=0\), a contradiction.
Finally Stokes' theorem gives \(\sum_{r,j}\alpha_{rj}=m\Phi(V)\).
\end{proof}

\subsection{A single hole}

On a disk a mode at energy \(3B\) can have a high-order zero at the
center. Removing a small central disk then has a smaller effect on
its Rayleigh quotient than moving the outer circle by a distance
comparable to the area removed. We use the constant field in the
same symmetric gauge throughout, with no additional flux at the origin.
In the Aharonov--Bohm problem treated by Li \cite[Theorem~1.2]{Li},
the magnetic field vanishes on the annulus.

\begin{proposition}\label{mag:annulus}
Fix \(B>0\) and an integer \(n\ge3\). Let \(R^2=2n/B\),
\(s^2=1+\epsilon^2/(2R^2)\) and
\(V_\epsilon=\{\epsilon<|z|<sR\}\).
For every sufficiently small \(\epsilon>0\),
\[
 \#\{j:\lambda_j(H_{B,V_\epsilon})<3B\}
       \ge n>\Phi(V_\epsilon)=n-B\epsilon^2/4 .
\]
For each such annulus there is a \(\lambda\in(B,3B)\) at which
\eqref{mag:symbol} fails even for the strict count, and
\eqref{mag:moments} fails for all sufficiently small \(\gamma>0\).
\end{proposition}

\begin{proof}
In angular mode \(j\ge0\), the radial operator is
\[
 -\partial_r^2-r^{-1}\partial_r+j^2/r^2-Bj+B^2r^2/4 .
\]
The functions
\[
 v_j(z)=z^j(j+1-B|z|^2/2)e^{-B|z|^2/4}
\]
solve the equation at \(3B\) and vanish at
\(R_j=\sqrt{2(j+1)/B}\), in agreement with the disk count in
\cite[Theorem~1.3]{BaurDisk}. For \(0\le j<n-1\) the disk of radius
\(R_j\) lies strictly inside the disk of radius \(R\). Extending
\(v_j\) by zero from the smaller disk gives quotient \(3B\) but
cannot minimize it in this angular mode, since the radial derivative
jumps at \(R_j\). A smooth trial of strictly smaller quotient therefore
exists in the larger disk. Indeed angular projection preserves
form convergence by rotational invariance. The quotient tends to
this strictly smaller value as \(\epsilon\downarrow0\) after cutting the trial off near zero by a radial function rising linearly
in \(\log r\) from zero at \(\epsilon\) to one at \(\sqrt\epsilon\).
The squared \(L^2\) norm of the cutoff gradient is
\(4\pi/|\log\epsilon|\).

For \(j=n-1\) we have \(R_j=R\). Normalize \(v_j\) on this disk and set
\(K_0=\|\nabla v_j\|^2\), \(M_0=\||z|v_j\|^2<R^2\).
The normalized dilation \(s^{-1}v_j(z/s)\) has quotient
\[
 q(t)=K_0/t-Bj+t B^2M_0/4,\qquad t=s^2.
\]
Since \(q(1)=3B\),
\[
 q'(1)=-(n+2)B+B^2 M_0/2<-2B.
\]
Thus the gain from dilation is at least \(B(s^2-1)\) for small
\(\epsilon\). Use a radial cutoff increasing from zero to one between
\(\epsilon\) and \(2\epsilon\) with derivative \(O(\epsilon^{-1})\).
The dilated function and its gradient are \(O(r^j)\) and \(O(r^{j-1})\)
near zero, uniformly for \(s\) near one. Hence the energy changes by
\(O(\epsilon^{2j})\) and the squared norm by \(O(\epsilon^{2j+2})\).
Since \(j\ge2\), the gain of order \(\epsilon^2\) survives.

The \(n\) trials are orthogonal both in mass and in the magnetic form.
Choose \(\lambda\) strictly between their largest quotient and \(3B\).
The strict count is at least \(n\), whereas the right side of
\eqref{mag:symbol} equals \(\Phi(V_\epsilon)<n\).
For this fixed \(\lambda\), letting \(\gamma\downarrow0\) in the two
finite sums in \eqref{mag:moments} gives limits equal to the strict count and \(\Phi(V_\epsilon)\),
respectively. Thus the moment bound also fails for small positive
\(\gamma\).
\end{proof}

\subsection{A positive relative excess above the lowest level}

A lattice of small holes gives a discrepancy proportional to the
area. Here we use the spectral gap between consecutive Landau levels
to control the cost of the cutoffs on an entire space of trials.

\begin{proposition}\label{mag:perforated}
For each integer \(m\ge1\) there exists \(c_m>0\) such that for every
\(B>0\) there are smooth bounded connected planar domains \(V\) of
arbitrarily large area satisfying
\[
    \#\{j:\lambda_j(H_{B,V})<E_m\}\ge (1+c_m)m\Phi(V).
\]
One may take disks with finitely many disjoint circular holes.
\end{proposition}

\begin{proof}
In the coordinate \(\zeta=\sqrt{B/2}\,z\) put
\[
  b=\partial_{\bar\zeta}+\zeta/2,\qquad
  b^\sharp=-\partial_\zeta+\bar\zeta/2.
\]
In these units \(\Phi(V)\) is the scaled area divided by \(\pi\), and
by \eqref{mag:scalar} a trial has quotient strictly below \(E_m\) precisely when
\(\|bu\|^2<m\|u\|^2\).
The whole-plane functions
\[
 \psi_{jl}=\frac{(b^\sharp)^l}{\sqrt{l!}}\,
       \frac{\zeta^j e^{-|\zeta|^2/2}}{\sqrt{\pi j!}},
 \qquad j,l\ge0,
\]
are orthonormal, with \(b^\sharp b\)-eigenvalues \(l\). This follows
by integrating by parts using \(b\psi_{j0}=0\) and
\([b,b^\sharp]=1\). In particular every finite sum \(v\) of modes with
\(l<m\) satisfies \(\|bv\|\le\sqrt{m-1}\|v\|\).

We need two estimates uniform on such sums. For any \(y\in\mathbb C\),
\begin{equation}\label{mag:local}
 |v(y)|^2\le C_m\int_{|\zeta-y|<1/4}|v(\zeta)|^2\,d\zeta ,
\end{equation}
where \(d\zeta\) denotes area. Indeed, \(e^{|\zeta|^2/2}v(\zeta)\)
is a polynomial of degree less than \(m\) in \(\bar\zeta\). Thus
\[
 g(t)=e^{|y+t|^2/2-|y|^2/2-\bar y t}v(y+t)
\]
is a polynomial in \(\bar t\) of degree less than \(m\) with entire
coefficients in \(t\). Its circular average at radius \(r\) is a
polynomial in \(r^2\) of degree less than \(m\) taking value \(v(y)\)
at zero. Evaluation at zero is bounded by a constant times the
\(L^2([0,1/16])\) norm of this polynomial. Apply Cauchy--Schwarz on
each circle and use \(|g(t)|=e^{|t|^2/2}|v(y+t)|\) to get
\eqref{mag:local}.

Next fix \(0<\eta<1/2\), let \(J=\lfloor(1-\eta)R^2\rfloor\),
and restrict to \(j<J\). Uniformly on the unit sphere of the resulting
\(mJ\)-dimensional space,
\begin{equation}\label{mag:tail}
 \int_{|\zeta|^2>(1-\eta/2)R^2}|v(\zeta)|^2\,d\zeta=o(1)
 \qquad(R\to\infty).
\end{equation}
Indeed the polynomial part of \(\psi_{jl}\) before normalization is
\((\bar\zeta-\partial_\zeta)^l\zeta^j\). For \(0<t<1\) radial
integration gives
\[
 \int e^{t|\zeta|^2}|\psi_{jl}|^2\,d\zeta
       \le C_{m,t}(1+j)^{C_m}(1-t)^{-j}.
\]
For a nonzero term with \(0\le p\le\min(j,l)\) derivatives the factorial ratio is
\((j+l-2p)!/j!\), and both this ratio and the coefficient are
polynomially bounded in \(1+j\). There are at most \(m\) terms.
Choose \(t\) small enough that
\((1-\eta)\log(1/(1-t))<t(1-\eta/2)\). The tail bound for each mode
is then exponentially small in \(R^2\). By Cauchy--Schwarz the sum of
these bounds controls \eqref{mag:tail}.

In the disk of radius \(R\) remove closed disks of radius
\(\epsilon<1/4\) about all square lattice points \(p\in\mathbb Z^2\)
with \(|p|\le R-1\). Set \(L=\log(1/(4\epsilon))\).
In each disk of radius \(1/4\) about \(p\) take the cutoff
\(\chi=\max\{0,\log(|\zeta-p|/\epsilon)/L\}\), and set \(\chi=1\)
elsewhere. The integral of \(|\nabla\chi|^2\) on each such disk is
\(2\pi/L\), and that of \(1-\chi^2\) is at most \(C/L\) by radial
integration. By \eqref{mag:local} the supremum of \(|v|^2\) there
is bounded by \(C_m\) times the mass on the concentric disk of radius
\(1/2\). These larger open disks are disjoint. Hence for \(\|v\|=1\),
\[
 \|(\partial_{\bar\zeta}\chi)v\|^2+\int(1-\chi^2)|v|^2\,d\zeta
 \le C_m/L .
\]
Fix \(\epsilon\) small and take \(\eta=\pi\epsilon^2/2\).
Let \(\theta\) be a smooth cutoff between zero and one, equal to
one up to radius \(\sqrt{1-\eta/2}\,R\), vanishing near and beyond
radius \(R\), with gradient bounded by \(C_\eta/R\).
The product rule and \eqref{mag:tail} give
\[
 \|\theta\chi v\|^2\ge1-C_m/L-o(1),\qquad
 \|b(\theta\chi v)\|\le\sqrt{m-1}+\sqrt{C_m/L}+o(1).
\]
The product has zero trace on every boundary circle. For \(L\)
sufficiently large depending on \(m\), then \(R\) large,
the map \(v\mapsto\theta\chi v\) is injective, and every nonzero
image is a strict Dirichlet trial. The number of holes is
\(\pi R^2+O(R)\) by comparison with unit squares. Thus
\[
 \Phi(V)=(1-\pi\epsilon^2)R^2+O(R),\qquad
 J=(1-\pi\epsilon^2/2)R^2+O(1).
\]
By min--max the strict count is at least \(mJ\). We may take
\(1+c_m\) anywhere between one and the limit of \(J/\Phi(V)\).
\end{proof}

\subsection{The high-level limit}

Suppose the field and the bounded open set can both vary. Can the
relative excess stay bounded away from zero along a sequence of
levels \(m\to\infty\)? This happens precisely if the ordinary planar
Dirichlet P\'olya inequality fails. The simply connected case of the
latter is known by Tang and Wang \cite[Theorem~1.2]{TW}.

\begin{proposition}\label{mag:limit}
Let \(V\) range over all nonempty bounded open sets in the plane.
Write \(N_{0,V}\) for the ordinary Dirichlet count including equality.
Then
\[
 \lim_{m\to\infty}\ \sup_{V,\, B>0}
   \frac{N_{B,V}((2m+1)B)}{m\Phi(V)}
   =\mathcal P,\qquad
 \mathcal P:=\sup_{V,\,\lambda>0}
       \frac{4\pi N_{0,V}(\lambda)}{\lambda|V|}.
\]
The same limit holds for the strict magnetic count. In particular,
convergence to one is equivalent to the non-strict Dirichlet
P\'olya inequality for all bounded planar open sets, since Weyl's
law on a square gives \(\mathcal P\ge1\).
\end{proposition}

\begin{proof}
Strict and inclusive free counts have the same supremum by increasing
the energy slightly. Dilating a set by \(t\) divides both the field and the energy by
\(t^2\), preserving the flux. Thus take the test energy to be one and put
\(B=(2m+1)^{-1}\). On a fixed domain every finite-dimensional space
of free trials with quotients strictly below one retains this property
for small \(B\), by uniform convergence of the forms on its unit sphere.
Since \(m\Phi(V)\to |V|/(4\pi)\), this gives the lower bound even
for the strict count. Applied just above one, the general bound
of Frank, Loss and Weidl \cite[Theorem~2.1]{FLW} gives
\(4\pi N_{B,V}(1)\le 2|V|\) for arbitrary \(V\), so \(\mathcal P\le2\).

For the reverse inequality tile the plane by squares of side
\(L=\sqrt m\), with a translation to be chosen. Enlarge each square
\(Q\) by \(s=\sqrt L\) on each side to an open square \(Q^+\).
There are real smooth cutoffs supported in \(Q^+\) with
\[
 \sum_Q\chi_Q^2=1,\qquad \sum_Q|\nabla\chi_Q|^2\le C/s^2 .
\]
Indeed take products of one-dimensional cutoffs equal to one on
the original intervals with derivatives \(O(1/s)\), then normalize
by the square root of the sum of squares. Averaging the translation
over a period cell we can arrange
\[
 \sum_Q |V\cap Q^+|\le (1+2s/L)^2 |V| .
\]
For \(u\) in the magnetic spectral subspace through one,
the product rule and \(\sum_Q\chi_Q\nabla\chi_Q=0\) give
\[
 \sum_Q\|(-\mathrm{i}\nabla-a)(\chi_Q u)\|^2
 \le(1+C/s^2)\|u\|^2.
\]
Let \(x_Q\) be the center of \(Q\). The map
\(u\mapsto(e^{-\mathrm{i} a(x_Q)\cdot x}\chi_Q u)_Q\) preserves the mass
and lands in \(\bigoplus_Q H^1_0(V\cap Q^+)\).
Since \(|a(x)-a(x_Q)|\le CBL\) on \(Q^+\), the triangle inequality
bounds the free Rayleigh quotient of the direct-sum image by
\(b_m=(\sqrt{1+C/s^2}+CBL)^2\).
Thus min--max on the direct sum gives
\[
 N_{B,V}(1)\le\sum_Q N_{0,V\cap Q^+}(b_m)
 \le \mathcal P\,\frac{b_m}{4\pi}(1+2s/L)^2|V|.
\]
Divide by \(m\Phi(V)\) and use \(b_m\to1\) and \(s/L\to0\).
\end{proof}

\section{The index on a closed surface}\label{sec:closed}

On a closed surface a solution of the first-order equations can lie in the
kernel of the scalar form. Counting such solutions in both complex
orientations will give the coefficient \(1/2\) of the nullity.
For a related use of a difference of squares in the normal second variation
of area, see Ball and Madnick \cite[Corollary~5.4 and (5.1)]{BallMadnick}.

Let \(X\) be a closed connected Riemann surface of genus \(g\), and \(E\)
a Hermitian vector bundle of rank \(m\) with a smooth unitary connection
\(\nabla\). Write \(K_X\) for the canonical bundle. In a holomorphic
coordinate \(z=x+\mathrm i y\) put
\[
 D=2\partial_{\bar z},\qquad P=2\nabla_{\bar z},\qquad
 P^\sharp=-2\nabla_z .
\]
We write only the coefficients of the forms. Thus \(Pw\) has type
\((0,1)\), and \(P^\sharp w\) has type \((1,0)\) for a section \(w\)
of \(E\). In a unitary frame \(P^\sharp\) is the formal adjoint
of \(P\) for flat coordinate area. We pair forms of like type by integrating the Hermitian
product of their coefficients against \(dx\,dy\). This convention is
invariant under holomorphic changes of coordinate. We use any smooth
conformal metric for Sobolev spaces of functions and sections.

Suppose \(M\) is a smooth section of \(K_X\otimes E\). Write \(Mu\)
for multiplication by its column of coefficients, so \(M^*w\) is the
coefficient of a scalar \((0,1)\)-form. We assume
\begin{equation}\label{cl:system}
 PM=0,\qquad [P,P^\sharp]=MM^* ,
\end{equation}
as identities on coefficients. The first says \(P(Mu)=M Du\).
The second prescribes the curvature, since
\([P,P^\sharp]=2\mathrm i[\nabla_x,\nabla_y]\).
In particular the Chern--Weil formula gives
\begin{equation}\label{cl:degree}
 D_E:=\deg E=\frac1{4\pi}\int_X M^*M\,dx\,dy .
\end{equation}
Our nondegeneracy assumption is
\begin{equation}\label{cl:nondeg}
 Pw=0,\quad M^*w=0\quad\Longrightarrow\quad w=0 .
\end{equation}

\begin{lemma}\label{cl:lemma}
Under \eqref{cl:system} and \eqref{cl:nondeg}, let \(i\) and \(\ell\)
be the negative index and nullity of
\[
 a(u)=\|Du\|^2-\|Mu\|^2,\qquad u\in H^1(X;\mathbb C).
\]
Then
\begin{equation}\label{cl:count}
 D_E+\tfrac12-(m+1)g
 \ \le\ i+\tfrac12\ell\ \le\ D_E+\tfrac12+mg .
\end{equation}
\end{lemma}

\begin{proof}
All dimensions below are complex. By Stokes' theorem \(\|Du\|^2\)
equals the Dirichlet energy, even for complex \(u\), since the integrated
cross term is a multiple of \(\int_X du\wedge d\bar u=0\).
In particular the nullspace of the form is invariant under conjugation.
We use the nonpositive spectral subspace for the chosen smooth metric.
It has dimension \(i+\ell\) by ellipticity and compactness.

Integration by parts in \eqref{cl:system} gives
\[
 \|P^\sharp w\|^2=\|Pw\|^2+\|M^*w\|^2,\qquad
 \langle P^\sharp w,Mu\rangle=\langle M^*w,Du\rangle .
\]
Here the adjoint calculation is local in unitary frames, with the
derivatives of the partition of unity summing to zero.
For every \(u\in H^1(X;\mathbb C)\) and \(w\in H^1(E)\) it follows that
\begin{equation}\label{cl:squares}
 a(u)=\|Du-M^*w\|^2+\|Pw\|^2-\|P^\sharp w-Mu\|^2 .
\end{equation}
To get a lower bound for the index we make both positive squares vanish.
For an upper bound we make the negative square vanish instead.

The first norm identity and \eqref{cl:nondeg} imply that \(P^\sharp\)
is injective. Up to sign, conjugation takes \(P^\sharp\) to twice the
Dolbeault operator on \(\bar E\), of degree \(-D_E\). The Dolbeault
operators here define holomorphic structures since \(X\) has complex
dimension one. Riemann--Roch gives
\begin{equation}\label{cl:coker}
 b:=\operatorname{codim}\operatorname{ran}
 \big(P^\sharp:H^1(E)\longrightarrow L^2(K_X\otimes E)\big)
 =D_E+m(g-1).
\end{equation}
The range is closed by ellipticity.

Define two spaces of functions by
\begin{equation}\label{cl:ZR}
 \begin{aligned}
 Z&=\{u\in H^1(X;\mathbb C): Pw=0,\ Du=M^*w
                      \text{ for some }w\in H^1(E)\},\\
 R&=\{u\in Z:P^\sharp w=Mu\}.
 \end{aligned}
\end{equation}
The section \(w\) is unique by \eqref{cl:nondeg}, and both \(w\) and
\(u\) are smooth by elliptic regularity. Put \(z_0=\dim Z\) and \(r=\dim R\).
There are at least \(D_E+m(1-g)\) independent solutions of \(Pw=0\)
by Riemann--Roch. Solvability of \(Du=M^*w\) imposes at most \(g\)
linear conditions on \(w\), since the scalar Dolbeault operator has
cokernel of dimension \(g\). The free additive constant in \(u\) gives
\(z_0\ge D_E+(m+1)(1-g)\).

On \(Z\), \eqref{cl:squares} reduces to the negative of a squared norm
with kernel \(R\). Moreover, \(R\) lies in the nullspace of \(a\) on
the whole form domain. Indeed, polarize \eqref{cl:squares} on pairs
and test \((u,w)\) for \(u\in R\) against any \((v,0)\).
In the other direction, on the nonpositive spectral subspace the condition
\(Mu\in\operatorname{ran} P^\sharp\) costs at most \(b\) dimensions.
Choose \(w\) with \(P^\sharp w=Mu\). Since \(a(u)\le0\), both remaining
squares vanish and \(u\in R\). Thus
\begin{equation}\label{cl:bounds}
 z_0-r\le i,\qquad i+\ell\le b+r.
\end{equation}

It remains to compare \(r\) with \(\ell/2\).
The nullspace contains \(R+\overline R\). If \(u\in R\cap\overline R\),
let \(w,v\) correspond to \(u,\bar u\), respectively. Then
\begin{equation}\label{cl:triple}
 \begin{aligned}
 Pw&=0, & P^\sharp w&=Mu, & Du&=M^*w,\\
 \overline{Pv}&=0, & \overline{P^\sharp v}&=\bar M u, &
 2\partial_z u&=\overline{M^*v}.
 \end{aligned}
\end{equation}
These equations prescribe both first derivatives of the triple
\((w,u,\bar v)\) as smooth complex-linear functions of its values.
There is no division by \(M\). Uniqueness for linear ordinary
differential equations along paths therefore makes evaluation at one
point injective, even at a zero of \(M\). We obtain
\begin{equation}\label{cl:intersection}
 \dim(R\cap\overline R)\le 2m+1,\qquad \ell\ge 2r-(2m+1).
\end{equation}
Inserting \(r-\ell/2\le m+1/2\) in \eqref{cl:bounds} gives
\[
 z_0-m-\tfrac12\le i+\tfrac12\ell\le b+m+\tfrac12.
\]
The bound for \(z_0\) and \eqref{cl:coker} give \eqref{cl:count}.
\end{proof}

\section{Harmonic spheres and spherical pullbacks}\label{cl:applications}

\subsection{The osculating bundle}
In genus zero the two bounds in \eqref{cl:count} coincide, independently
of the rank. To prove Ejiri's proposed identity, we construct a bundle
and a column satisfying \eqref{cl:system} and \eqref{cl:nondeg} with
\(M^*M\,dx\,dy=|\nabla F|^2\,dA\). The degree \(2d\) will then
follow from \eqref{cl:degree}.

\begin{proof}[Proof of Theorem~\ref{thm:harmonic}]
Let \(F:S^2\to S^q\) be nonconstant. In the complexification of
\(\mathbb R^{q+1}\) denote the bilinear Euclidean product by a dot.
Write \(F_j=\partial_z^j F\), with \(F_0=F\). Harmonicity gives
\[
 \partial_{\bar z}F_1=-(F_z\cdot F_{\bar z})F .
\]
In particular \(\partial_{\bar z}F_j\) is a smooth linear combination
of \(F_0,\ldots,F_{j-1}\) for \(j\ge1\).

We recall the isotropy argument of Calabi \cite{Calabi} and
Barbosa \cite{Barbosa}. The relations we need are
\begin{equation}\label{cl:isotropy}
 F_j\cdot F_k=0 \qquad(j+k>0).
\end{equation}
For \(j+k=1\) differentiate \(F\cdot F=1\). Suppose the relations
hold up to total order \(s-1\), and let \(j+k=s\) with \(j,k>0\).
Then \((F_j\cdot F_k)\,dz^s\) is a global differential, since every
extra term in a change of coordinates has lower positive total order.
It is holomorphic by the preceding formula for \(\partial_{\bar z}F_j\)
and the induction hypothesis. There are no nonzero holomorphic
\(s\)-differentials on \(S^2\). Differentiating \(F_0\cdot F_{s-1}=0\)
now gives \(F_0\cdot F_s=0\).

Let \(m\) be maximal such that \(W=F_1\wedge\cdots\wedge F_m\) is
nonzero somewhere. By \eqref{cl:isotropy} the span in the complexified
tangent space of \(S^q\) is isotropic, so \(1\le m\le q/2\).
Where \(W\ne0\), let \(E\) be this span. We need a smooth bundle
even at points where these particular generators become dependent.

Put \(A=-F F_{\bar z}^{\,t}\). Differentiating \(F\cdot F_j=0\)
shows that \(\partial_{\bar z}F_j-AF_j\) lies in the span of
\(F_1,\ldots,F_{j-1}\). On a small coordinate disk choose a smooth
invertible matrix \(Y\) solving \(\partial_{\bar z}Y=AY\).
Indeed, if \(T\) is the Cauchy transform on the disk of radius \(s\),
its \(L^\infty\) operator norm is \(O(s)\) by integration of the
absolute kernel. Thus \(Y=I+T(AY)\) has a solution uniformly close
to \(I\), smooth in the interior by elliptic regularity. Now
\[
 (Y^{-1}F_1)\wedge\cdots\wedge(Y^{-1}F_m)
\]
is holomorphic, since each differentiated factor repeats a preceding
one. Coordinate changes multiply \(W\) by a nowhere vanishing scalar.
Hence its zeros are isolated by the identity theorem and connectedness.
At each zero divide the holomorphic wedge by the largest common power
of the local parameter. Its value remains decomposable by closedness
of the Grassmannian in projective space. Applying \(Y\) to the resulting
planes extends \(E\) smoothly. These extensions agree by continuity.

Give \(E\) the induced Hermitian metric and projected connection.
By maximality of \(m\), \(\partial_z\) takes sections of \(E\) into
\(E\) on the regular set. There \(\partial_{\bar z}\) takes them into
\(E+\mathbb C F\). Both assertions extend by continuity. Set \(M=2F_z\),
the coefficient of an \(E\)-valued differential. The harmonic map
equation gives \(PM=0\). For every section \(w\) of \(E\), differentiating
\(F\cdot w=0\) gives the normal component in
\[
 2\partial_{\bar z}w=Pw-FM^*w,\qquad -2\partial_z w=P^\sharp w .
\]
Commuting the two ambient derivatives and projecting onto \(E\)
yields \(PP^\sharp w=P^\sharp Pw+MM^*w\). If \(Pw=M^*w=0\),
then \(w\) is a holomorphic vector on the sphere, hence constant.
Repeated \(\bar z\)-differentiation of \(F\cdot w=0\) shows that \(w\)
is Hermitian orthogonal to every \(F_j\), so \(w=0\) on the regular
set and hence everywhere.

Finally \(M^*M\,dx\,dy=4(F_z\cdot F_{\bar z})\,dx\,dy\)
is the density \(|\nabla F|^2\,dA\) for the round domain metric.
Thus \(D_E=2d\) by \eqref{cl:degree}, and \eqref{cl:count} gives
\(2i+\ell=4d+1\). For a constant map the same identity follows
from \(i=d=0\) and \(\ell=1\).
\end{proof}

\subsection{The higher spherical levels}
The degree calculation for a meromorphic map can be made on the
target sphere before taking a pullback. This also gives an explicit
system for every integer \(m\ge1\).

\begin{proof}[Proof of Theorem~\ref{thm:pullback}]
On the round sphere use the coordinate \(\zeta\) with conformal factor
\(\rho=2/(1+|\zeta|^2)\). Put \(c_j=m(m+1)-j(j+1)\) for
\(0\le j\le m\). On the smooth direct sum of the first \(m\) positive
tensor powers of the complex tangent line take unitary frames indexed
by \(0,\ldots,m-1\). Specify the \((0,1)\) part of a unitary connection
and the column \(M\) by
\begin{equation}\label{cl:ladder}
 \begin{aligned}
 P_{jj}&=2\partial_{\bar\zeta}-(j+1)2\partial_{\bar\zeta}\log\rho,
 & M&=\sqrt{c_0}\rho e_0,\\
 P_{j-1,j}&=-\sqrt{c_j}\rho \quad(1\le j<m).
 \end{aligned}
\end{equation}
All other entries vanish. For the reciprocal chart
\(\eta=\varphi(\zeta)=1/\zeta\), put
\(J_{jj}=(\overline{\varphi'}/|\varphi'|)^{j+1}\) and let \(J\) be
diagonal. The identities \(\rho_\zeta=|\varphi'|(\rho_\eta\circ\varphi)\)
and \(\partial_{\bar\zeta}\log J_{jj}
=(j+1)\partial_{\bar\zeta}\log|\varphi'|\) give
\[
 P_\zeta\big(J(w\circ\varphi)\big)
  =\overline{\varphi'}J\big((P_\eta w)\circ\varphi\big),\qquad
 M_\zeta=\varphi' J(M_\eta\circ\varphi).
\]
These are precisely the transition rules for the indicated connection
and differential.

The first row gives \(PM=0\). Write \(A_j=P_{jj}\) and take formal
adjoints with respect to flat coordinate area. The relation
\(A_{j-1}^\sharp(\rho v)=\rho A_j^\sharp v\) cancels the off-diagonal terms of
\([P,P^\sharp]\). Since \(-\Delta\log\rho=\rho^2\), its \(j\)th
diagonal entry is
\[
 \rho^2\big(2(j+1)+c_{j+1}-\mathbf 1_{\{j>0\}}c_j\big).
\]
The difference \(c_j-c_{j+1}=2(j+1)\) leaves just \(c_0\rho^2\)
in the first position. This proves \eqref{cl:system}.

Pull back by \(f:X\to S^2\). If \(P=2\partial_{\bar\zeta}+B\)
in the target chart, the pulled-back expressions are
\[
 2\partial_{\bar z}+\overline{f'}(B\circ f),\qquad
 f'(M\circ f).
\]
We keep the notation \(E,P,M\) for the pullbacks. Curvature gains the
factor \(|f'|^2\), so \eqref{cl:system} holds across the branch set,
with \(M^*M=m(m+1)\sigma\), where \(\sigma=\rho(f)^2|f'|^2\).
Away from that set \(M^*w=0\) forces the first component of \(w\)
to vanish. The rows of \(Pw=0\) then force each successive component
to vanish. Smoothness gives \eqref{cl:nondeg} everywhere.

For completeness, the scalar form in Lemma~\ref{cl:lemma} counts the
Friedrichs spectrum of the pullback metric at \(m(m+1)\). Its mass
measure is \(\sigma\,dx\,dy\), of total mass \(4\pi d\).
The sum of Dirichlet energy and weighted squared norm is equivalent
to the squared \(H^1\) norm for a smooth reference metric. Otherwise
a sequence of unit \(H^1\) norm with vanishing energy and mass would
converge along a subsequence in \(L^2\) to a constant of zero mass,
hence to zero. Smooth functions supported away from the branch points
are dense in this norm. At each such point a cutoff rising linearly in
\(\log|z|\) from zero at radius \(\epsilon^2\) to one at radius
\(\epsilon\) costs energy \(2\pi/|\log\epsilon|\). Applying these
cutoffs to smooth functions and smoothing away from the points gives
the assertion. Compact embedding into the weighted \(L^2\) space and
the min--max principle now identify \(i\) with the count strictly below
the level, including the constant, and \(\ell\) with its multiplicity.

By \eqref{cl:degree}, \(D_E=m(m+1)d\). Substitution in
\eqref{cl:count} gives the genus bound and, for \(g=0\),
\(2i+\ell=2m(m+1)d+1\).
\end{proof}

\section{Characters of a torus}\label{sec:torus}

Suppose now that \(X=\mathbb R^2/\Lambda\) is a flat torus and \(f:X\to S^2\)
is meromorphic of degree \(d>0\). Let \(\sigma\) be the spherical area
density of \(f\) with respect to flat area. For a unitary character
\(\chi:\Lambda\to S^1\), consider functions satisfying
\(u(x+a)=\chi(a)u(x)\) for \(a\in\Lambda\). Write \(i_\chi,\ell_\chi\)
for the negative index and nullity of
\[
 \mathfrak a_\chi(u)=\int_X \big(|\nabla u|^2-m(m+1)\sigma|u|^2\big)\,dA
\]
on the corresponding \(H^1\) space. Put \(D_E=m(m+1)d\).

\begin{theorem}\label{thm:torus}
For a meromorphic map \(f:X\to S^2\) of degree \(d>0\)
on a torus, each integer \(m\ge1\) and every unitary character
\(\chi\ne1\),
\[
                   2i_\chi+\ell_\chi=2D_E .
\]
For Haar-almost every character we have \(\ell_\chi=0\) and
\(i_\chi=D_E\). For the trivial character one has
\(i_1\le D_E\) and \(\ell_1\ge 2m+1\).
\end{theorem}

\begin{proof}
We first exhibit a global frame of solutions of \eqref{cl:triple} for
the untwisted pullback. On the round target itself, with \(f\) the
identity, the spherical harmonics give \(i=m^2\) and \(\ell=2m+1\).
Here \(b=m^2\) by \eqref{cl:coker}, so \eqref{cl:bounds} gives
\(r\ge2m+1\). Thus \(R\) is the entire nullspace, as is \(\overline R\).
The corresponding triples are linearly independent at every point
by uniqueness along paths. There are \(2m+1\) of them, the rank of
\(E\oplus\mathbb C\oplus\bar E\). Pulling back their values along \(f\)
preserves independence, and pulling back the equations as one-forms
shows that they remain solutions everywhere, including at branch points.
Pullback of the spherical harmonics in particular gives
\(\ell_1\ge2m+1\). Since \(b=D_E\) and \(r\le\ell_1\), the upper
bound in \eqref{cl:bounds} gives \(i_1\le D_E\).

For \(\chi\ne1\), tensor both the scalar and vector bundles with
the flat character line. In parallel local frames the calculations
leading to \eqref{cl:coker} and \eqref{cl:bounds} are unchanged.
The flat line has degree zero. Conjugation now changes the twist,
so the intersection argument requires a separate step. In particular the
successive equations for the spherical pullback still give
\eqref{cl:nondeg}. The scalar Dolbeault operator is now invertible.
Its index is zero, and a holomorphic section has zero energy by
Stokes' theorem, since \(\bar u\,du\) descends to the torus. Such
a section is parallel and must vanish. Define \(Z_\chi,R_\chi\)
by \eqref{cl:ZR} with the same twist. Thus
\(\dim Z_\chi\ge D_E\), and with \(r_\chi=\dim R_\chi\) we have
\begin{equation}\label{eq:twisted}
 D_E-r_\chi\le i_\chi,\qquad i_\chi+\ell_\chi\le D_E+r_\chi .
\end{equation}

Conjugation exchanges \(\chi\) and \(\chi^{-1}\).
An element of \(R_\chi\cap\overline{R_{\chi^{-1}}}\) gives a triple
on the universal cover transforming by \(\chi\). It is a constant
linear combination of the periodic frame constructed above, since
one can match its value at any point. It must therefore vanish. The
two subspaces lie in the nullspace at \(\chi\), so
\[
 r_\chi+r_{\chi^{-1}}\le\ell_\chi
 \le 2\min\{r_\chi,r_{\chi^{-1}}\}.
\]
The second inequality follows by applying \eqref{eq:twisted} to both
characters, which have equal indices and nullities. Equality throughout
forces \(i_\chi=D_E-\ell_\chi/2\).

For the almost-everywhere assertion we give the complex momentum
argument of Thomas \cite{Thomas}, cf.\ Kuchment
\cite[Theorems~5.19--5.20]{Kuchment}. Write \(\chi(a)=e^{\mathrm{i}p\cdot a}\).
On periodic functions the operator becomes
\(H(p)=(-\mathrm{i}\nabla+p)^2-m(m+1)\sigma\).
Fix \(0\ne a\in\Lambda\), \(e=a/|a|\) and real \(p_\perp\perp e\).
Put \(p=p_\perp+\zeta e\), continuing the square polynomially in
\(\zeta\). Then \(H(p)(1-\Delta)^{-1}\) is identity plus an entire
compact family. At \(\zeta=\pi/|a|+\mathrm{i}\tau\) each free Fourier eigenvalue
has imaginary part of modulus at least \(2\pi|\tau|/|a|\), since
\(q\cdot a\in2\pi\mathbb Z\) for every reciprocal lattice vector \(q\).
For large \(|\tau|\) the bounded potential is absorbed by a Neumann
series. Analytic Fredholm theory gives a discrete exceptional set on
each such complex line. Fubini's theorem proves the assertion on
the real character torus.
\end{proof}

\section{Concluding remarks}
For which \(\gamma>0\) does \eqref{mag:moments} hold on every smooth
bounded connected planar domain? Validity at one exponent implies
validity at every larger exponent, by integration against a positive
power kernel and the beta integral, as in Aizenman and Lieb
\cite{AL}. The infimum \(\gamma_*\) therefore
satisfies \(0<\gamma_*\le1\), by Proposition~\ref{mag:annulus}
and \cite[(2.9)]{FLW}. Is \(\gamma_*=1\)?

The small hole in Proposition~\ref{mag:annulus} illustrates a
difficulty with this question. Keep \(B,n\) fixed. By inclusion in
the disk of radius \(sR\), Theorem~\ref{thm:landau} bounds the count
through \(3B\) by \(n\) for small \(\epsilon\).
Inclusion in the disk of radius \(2R\) gives a uniform lower bound
\(B+\delta\) for the first eigenvalue, with \(0<\delta<2B\).
Throughout \(B<\lambda\le3B\) the moment is consequently at most
\[
 n\left(1-\frac{\delta}{2B}\right)^\gamma(\lambda-B)^\gamma .
\]
For each fixed \(\gamma>0\), the coefficient is smaller than
\(\Phi(V_\epsilon)\) once \(\epsilon\) is sufficiently small.
Thus shrinking the hole restores the moment bound in this interval
even though the counting bound continues to fail.

For the torus, how often is the upper bound for the trivial
character attained? On the smooth compactification of
\(w^2=z(z^2-1)\), consider the degree-three functions \(f_t=tw\),
\(t>0\). At \(m=1\), Nayatani \cite[Theorem~5]{Nayatani} found a
nonempty interval on which \(i_1=6\). See also
Sarenhu \cite[Theorem~5.1]{Sarenhu} in these coordinates.
At \(m=2\), is there a \(t>0\)
with \(i_1=18\)? Theorems~\ref{thm:pullback} and~\ref{thm:torus}
give \(2i_1+\ell_1\le41\) and \(\ell_1\ge5\), so attainment would
force \(\ell_1=5\).
The almost-everywhere conclusion of Theorem~\ref{thm:torus}
varies the character, whereas here the character is fixed.

\section*{AI statement}
OpenAI's GPT-6.3 Astra, Anthropic's Claude Fable~5.2
and Google's Gemini Carbon assisted with the proofs, exposition, revision
and review. The author takes full responsibility for all mathematical
results and the contents of this manuscript.

\end{document}